\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={A representation of autological elementary toposes by ordinary categories of classes},
  pdfauthor={Zhenyu Sun}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}

\newcommand{\E}{\mathcal E}
\newcommand{\C}{\mathcal C}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\yo}{\mathsf y}
\newcommand{\Ps}{\mathsf P_{\mathrm r}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\Sm}{\operatorname{Small}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\forces}{\Vdash}
\newcommand{\st}{\mathrm{st}}
\newcommand{\Top}{\mathbf{1}}

\title{A representation of autological elementary toposes\\by ordinary categories of classes}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that an essentially small elementary topos is autological if and only if it is equivalent to the full subcategory of small objects in an ordinary category of classes that satisfies separation and is well-generated by its small objects. We construct a sheaf of labels in which labellings extend along monomorphisms in each slice of the original topos. This property translates quantification over labels and their iterated powerclasses into stack quantification over objects and arrows. By autology, the restriction of each definable predicate to a representable test comes from a subobject in the original topos. For a nondegenerate topos, finite support precludes an initial algebra for the small powerclass functor in the resulting category. Adjoining quotients of definable equivalence relations preserves the small objects and yields an exact category in which this functor has an indexed initial algebra.
\end{abstract}

\tableofcontents

\section{Introduction}\label{intro}

In a category of classes, separation requires every monomorphism to be small. In particular, any subobject of a small family must be small over the same base. In the stack semantics of an elementary topos the corresponding principle is \emph{autology}. It requires a classifying subobject for each sentence, including those that quantify over arbitrary objects and arrows. Shulman proved that separation implies autology for the small objects of a well-generated category of classes~\cite[Corollary~10.10]{Sh}. He asked whether every autological topos can be recovered in this way~\cite[pp.~6--7 and~57--58]{Sh}.

We work in a classical external metatheory with choice. All external size statements refer to a fixed ambient universe. We replace an essentially small topos by a small equivalent category in this universe. We assume neither classical logic nor choice internally, and the representation requires no natural numbers object.

At a stage~$U$ of an elementary topos~$\E$, object variables range over objects of~$\E/U$ and arrow variables over morphisms in this slice. Write~$\forces_{\st}$ for stack forcing. The topos~$\E$ is autological if for every stage~$U$ and every sentence~$\varphi$ with parameters in~$\E/U$ there is a subobject~$D\into U$ such that for every~$a:V\to U$,
\begin{equation*}
 V\forces_{\st}a^*\varphi\quad\Longleftrightarrow\quad a\text{ factors through }D\,.
\end{equation*}
Here and below we use the conventions of~\cite[Definitions~7.2, 7.5 and~7.8]{Sh}.

\begin{thm}[Representation]\label{main}
Let~$\E$ be an essentially small elementary topos. Then~$\E$ is autological if and only if there is an ordinary category of classes~$\C$ with a representing map~$\pi$ such that
\begin{equation*}
 \E\simeq\Sm(\C)\,,
\end{equation*}
where~$\Sm(\C)$ is the full subcategory of small objects, $\C$ is well-generated by these objects, and every monomorphism in~$\C$ is small.
\end{thm}

The implication from a representation to autology follows from Shulman's result. Indeed, an equivalence induces equivalences of slices preserving pullbacks, finite unions and regular epimorphisms. By induction on formulas it therefore preserves and reflects stack forcing, and transports classifying subobjects. We prove the other implication.

\paragraph{Small maps and generation.}
We use the axioms of~\cite[Definitions~10.1, 10.2, 10.4 and~10.9]{Sh}. A positive Heyting category is a regular category with disjoint, pullback-stable finite coproducts and right adjoints to inverse image on subobjects. In such a category fix a map~$\pi:E_*\to S$. A map~$f:X\to Y$ is \emph{small} if there are a regular epimorphism~$e:Y'\onto Y$ and a map~$u:Y'\to S$ with~$e^*f\cong u^*\pi$ over~$Y'$. An object is small if its map to the terminal object is small.

For a category of classes we require that, whenever~$g$ is small, $gf$ is small exactly when~$f$ is small. In each slice the full subcategory of small maps must be positive Heyting, with the inclusion preserving this structure. Each small map must also be exponentiable. These are the external conditions following Definition~10.2 of~\cite{Sh}.

Well-generation means that small objects form a strong generator and satisfy three further conditions. A regular epimorphism onto a small object admits a refinement by a regular epimorphism with small domain. A binary union covering a small object admits a refinement by two small subobjects. Finally, a small object admitting a map to~$0$ is initial.

\paragraph{Why labels suffice.}
Shulman recovers~$\E$ as the small objects of the category of sheaves for the coherent topology~\cite[Proposition~10.7]{Sh}. A sheaf subobject of a representable need not itself be representable, as the example in Section~\ref{size} illustrates. Awodey, Butz, Simpson and Streicher obtain separation in a category of superideals by equipping the topos with a superdirected structural system of inclusions~\cite[Theorem~8.13]{ABSS}. Such a system forces a topos that is small in the same metatheory to be degenerate~\cite[Proposition~3.16]{ABSS}.

We embed each representable into a common sheaf~$M$ and allow many labellings of the same object. Only finitely many coordinates of~$M$ are needed to interpret a given tuple on a representable test. A new quantified variable can require more labels. The extension lemma in Section~\ref{labels} allows us to realise any enlargement of a support by a monomorphism while keeping the old labels. Sections~\ref{types} and~\ref{translation} use this observation to express the truth of a formula on a test by a single stack sentence. Autology now supplies the classifier needed for separation. Sections~\ref{classes} and~\ref{generation} construct the category and prove Theorem~\ref{main}.

The finite number of parameters in a definition imposes a restriction on maps. A definable map takes inputs in any chart supporting its parameters to outputs in that chart. Section~\ref{powerclasses} uses this to rule out a monomorphism from a powerclass into its underlying object when~$\E$ is nondegenerate. Passing to quotients removes this obstruction without changing the small objects (Theorem~\ref{exact}). In the exact category, pointed well-founded graphs modulo bisimilarity give an indexed initial algebra for the powerclass functor (Theorem~\ref{good}). If~$\E$ has a natural numbers object, this yields a good material model in the sense of~\cite[Definition~10.11]{Sh}. Section~\ref{size} explains the role of the external universe.

\section{Labels and relative extension}\label{labels}

We need a sheaf in which we can label the elements of any object of~$\E$. The key requirement concerns a family over~$U$. When we enlarge the family, we must be able to label the new elements while retaining the old labels and keeping the labelling injective in each fibre.

Let~$\Hh=\Sh(\E,J_{\mathrm{coh}})$ be the topos of sheaves for the coherent topology, and let~$\yo:\E\to\Hh$ be the Yoneda embedding. A basis for the topology consists of the finite jointly epimorphic families. The topology is subcanonical, and the representables generate~$\Hh$. The functor~$\yo$ preserves finite limits, regular images and finite coproducts. Indeed, a regular epimorphism gives a cover, and a map into a finite coproduct decomposes its domain into a covering family of summands. By full faithfulness, $\yo$ also reflects these structures. In particular, $\yo$ preserves effective quotients of equivalence relations, since it preserves both kernel pairs and regular epimorphisms. Filtered colimits in~$\Hh$ are computed pointwise, as the sheaf condition for each basic cover involves only finite limits of sets.

For a finite subset~$F\subseteq\operatorname{Ob}(\E)\times\mathbb N$ in the metatheory, set
\begin{equation*}
 B_F=\prod_{(D,n)\in F}\Pow_{\E}D,\qquad
 M=\colim_F \yo B_F\,.
\end{equation*}
For~$F\subseteq G$, the transition~$B_F\into B_G$ assigns to each new coordinate the full subobject of the corresponding~$D$. Projection onto the old coordinates splits this monomorphism. We call the induced inclusions~$\yo B_F\into M$ the \emph{charts} of~$M$. Every map~$\yo K\to M$ factors through a chart, and any finite list of such maps factors through a common chart. The singleton map~$D\into\Pow_\E D$ embeds~$\yo D$ into~$M$ using just one coordinate. The external index~$n\in\mathbb N$ lets us use another copy of the same power object whenever we need a fresh coordinate.

\begin{lem}[Relative extension]\label{extension}
Let~$i:K\into L$ be a mono of~$\E/U$ and suppose given a mono
\begin{equation*}
 a:\yo K\into \yo U\times M\quad\text{over }\yo U\,.
\end{equation*}
There is a mono~$b:\yo L\into\yo U\times M$ over~$\yo U$ with~$b\,\yo i=a$.
\end{lem}
\begin{proof}
Factor the second coordinate of~$a$ through~$\yo B_F$. Thus we have a map~$c:K\to B_F$ for which~$(p_K,c):K\to U\times B_F$ is monic, where~$p_K:K\to U$ is the structure map. Only the pair needs to be monic, since different fibres may reuse a label.

For~$(D,n)\in F$, the coordinate~$c_{D,n}$ is a subobject of~$K\times D$. Composing its inclusion with~$i\times 1_D$ extends it to a subobject of~$L\times D$ whose restriction to~$K\times D$ is the original subobject. Together the extensions give~$d:L\to B_F$ with~$di=c$. Choose a fresh coordinate~$(L,m)$ and take its value at~$x:L$ to be
\begin{equation}\label{tag}
 t(x)=\{z:L\mid z=x\ \vee\ x\in iK\}\quad\in\Pow_{\E}L\,.
\end{equation}
On~$iK$ this is the full subobject, so~$(d,t)$ extends~$c$ under the prescribed chart transition.

Suppose~$p_L(x)=p_L(x')$, $d(x)=d(x')$, and~$t(x)=t(x')$. Testing the last equality at~$x$ and at~$x'$ gives
\begin{equation*}
 (x=x'\ \vee\ x'\in iK)\ \wedge\ (x=x'\ \vee\ x\in iK)\,.
\end{equation*}
By distributivity, either~$x=x'$ or both are in~$iK$. In the second case the monicity of~$(p_K,c)$ gives~$x=x'$ as well. This intuitionistic argument proves that~$(p_L,d,t)$ is monic. Its composite with the chart inclusion gives~$b$.
\end{proof}

\begin{rem}
Formula~\eqref{tag} uses a disjunction in the internal logic of~$\E$. It requires no decision as to whether~$x$ lies in~$iK$. We shall apply the lemma after arbitrary changes of base, choosing an extension separately in each slice.
\end{rem}

\section{Types and their interpretations on supports}\label{types}

A label is a section of~$M$. To quantify over families of labels, and later over graphs of maps, we use a restricted power object. The restriction refers only to representability in~$\Hh$.

\begin{defn}\label{defrep}
A \emph{test} of a sheaf~$Y$ is a map~$\yo U\to Y$. A sheaf map~$X\to Y$ is \emph{representable on tests} if the domain of its pullback along each test is isomorphic to a representable. For a sheaf~$T$ put
\begin{equation*}
  (\Ps T)(U)=
  \{R\into\yo U\times T\mid R\text{ is representable}\}\,,
\end{equation*}
where subobjects are taken up to isomorphism over the displayed target.
\end{defn}

\begin{lem}[Restricted power objects]\label{power}
With restriction by pullback, $\Ps T$ is a sheaf. Its membership relation in~$T\times\Ps T$ induces a natural bijection between maps~$Y\to\Ps T$ and subobjects~$R\into Y\times T$ for which~$R\to Y$ is representable on tests. Representability on tests descends along sheaf epimorphisms of the base.
\end{lem}
\begin{proof}
Suppose a sheaf over~$\yo U$ becomes representable on a finite jointly epimorphic family over~$U$. Since~$\yo$ preserves finite coproducts, we may combine the family into a single regular epimorphism~$V\onto U$ with representable restriction~$\yo D\to\yo V$. The descent isomorphism over~$\yo(V\times_U V)$ between its two pullbacks is the Yoneda image of one in~$\E$, including the cocycle condition. Effective descent for objects along regular epimorphisms in a pretopos gives an object over~$U$. Concretely, take the quotient of~$D$ by the equivalence relation identifying an element with its transports along~$V\times_U V$. The identity and cocycle laws make this an equivalence relation. Pulling the quotient back to~$V$ recovers~$D$ since transport to a given base point exists and is unique. Its Yoneda image recovers the original sheaf by descent.

Suppose that~$X\to Y$ becomes representable on tests over an epimorphism~$Y'\onto Y$. Each test of~$Y$ lifts to~$Y'$ on a finite cover of its domain. The argument just given applies to the pullback of~$X$ along this test.

Now~$\Ps T$ is the subpresheaf of the ordinary sheaf power object consisting of subobjects with representable domain. The condition is stable under restriction to representable stages by finite limits and is local by descent. Thus it is a subsheaf, with membership inherited from the sheaf power object. Its classification property follows by testing the ordinary classifying map on the generating representables.
\end{proof}

Use the many-sorted language whose types are the formal expressions
\begin{equation*}
 T ::= M\ \mid\ \yo D\ (D\in\E)\ \mid\ T_1\times T_2\ \mid\ T_1+T_2\ \mid\ \Ps T_1\,.
\end{equation*}
We use the same notation for a type and its interpretation in~$\Hh$. Equality compares terms of a single type. The other primitives are membership between~$T$ and~$\Ps T$, pairing, projections and coproduct injections. For every global section of a type, the language has a constant denoting that section. Formulas are finite and use intuitionistic first-order logic. Definability always refers to these formulas, with the indicated constants. In particular, an isomorphism of the underlying sheaves does not identify two formal types.

\begin{lem}[Naming small tests]\label{naming}
Every sheaf map~$h:\yo U\to T$ has definable graph.
\end{lem}
\begin{proof}
Its graph in~$\yo U\times T$ has domain~$\yo U$. By Definition~\ref{defrep} it is a global section~$c$ of~$\Ps(\yo U\times T)$. The formula~$(u,t)\in c$ defines the graph.
\end{proof}

To interpret a finite tuple of sections inside~$\E/U$, we need only the labels occurring in the tuple. A \emph{support over~$U$} consists of an object~$K\to U$ of~$\E/U$ together with a mono~$a:\yo K\into\yo U\times M$ over~$\yo U$. Write~$T_U[K]$ for the object of~$\E/U$ obtained by interpreting~$M$ as~$K$, each~$\yo D$ as~$U\times D\to U$, and the remaining constructors by products, coproducts and ordinary power objects in the slice. For a mono~$i:K\into L$ in~$\E/U$, the induced mono~$T_U[i]:T_U[K]\into T_U[L]$ acts by~$i$ on labels and by the identity on representable types. Use the induced maps on products and sums, and direct image along the corresponding mono on power objects. Use~$\yo_U$ for the functor~$\E/U\to\Hh/\yo U$ induced by Yoneda. Write~$T|_U$ for~$\yo U\times T$ over~$\yo U$.

\begin{lem}[Interpretation on a support]\label{bounded}
A support~$a$ induces a monomorphism
\begin{equation*}
   j^a_T:\yo_U(T_U[K])\into T|_U\,.
\end{equation*}
These maps commute with base change along~$V\to U$. If~$b$ is a support on~$L$ extending~$a$ along~$i:K\into L$, then~$j_T^b\circ\yo_U(T_U[i])=j_T^a$. They preserve and reflect equality and membership between supported terms. Every section of~$T$ on~$U$ comes from~$T_U[U\times B_F]$ for some~$F$, using the chart support~$U\times B_F$. One~$F$ suffices for finitely many sections.
\end{lem}
\begin{proof}
For~$M$ use~$a$, and for~$\yo D$ use the identity. Products and sums follow by finite limits and disjoint coproducts. For the power step, over~$V\to U$ a section of the ordinary power object of~$T_U[K]$ is a subobject of~$V\times_U T_U[K]$ in~$\E$. Applying Yoneda and composing with~$j^a_T$ on that test yields an element of~$(\Ps T)(V)$. The map on sections is injective because~$j^a_T$ is monic and Yoneda is fully faithful. Testing whether a supported element lies in the resulting subobject amounts to factoring through the original mono in~$\E/V$. This proves the assertion for membership. These constructions commute with restriction since slice power objects are stable under pullback and the direct images used here are compositions of monos. They commute with support extension by the same description.

For the factorisation assertion, use induction on~$T$. The case of~$M$ is the chart property, and a representable type is independent of the support. For a product take a common chart for its two components. A section of a sum decomposes~$U$ into two summands. The corresponding map to~$1+1$ is a map into~$\yo(1+1)$, so this partition is already in~$\E$. Apply induction to each part and take a common chart. A section of~$\Ps T$ is a mono~$\yo D\into\yo U\times T$. By induction its~$T$-component factors through one chart interpretation, that is, through~$\yo(T_{\Top}[B_F])$, where~$\Top$ denotes the terminal stage. Here we use~$T_D[D\times B_F]\cong D\times T_{\Top}[B_F]$ by stability under base change. Hence the mono is induced by a subobject~$D\into U\times T_{\Top}[B_F]$ in~$\E$. This is exactly the required section of the slice power object. Directedness gives simultaneous factorisation.
\end{proof}

\section{Eliminating labels on representable tests}\label{translation}

Given a support~$a$ on~$K$, the bounded objects~$T_U[K]$ suffice to interpret the atomic formulas at supported arguments. A quantified variable may take values involving further labels. We account for these values by quantifying over all monomorphisms~$K\into L$ in the slice. The resulting formula mentions~$K$ and the bounded arguments, but neither~$M$ nor the labelling~$a$.

First replace the finitely many constants in a formula by additional free variables. We transport their values along with the rest of the tuple. Throughout this section we abbreviate~$T_U[K]$ to~$T[K]$ when the stage is understood.

\paragraph{Diagrams in the stack language.}
Each bounded construction abbreviates a finite diagram of objects and arrows with its defining properties. For example, a power object of~$D$ consists of an object~$P$ and a monomorphism~$R\into P\times D$ such that for every~$Z$ and every mono~$A\into Z\times D$ there is a unique~$h:Z\to P$ for which~$A$ is the pullback of~$R$ along~$h\times 1_D$. The pullback condition itself is a universal property in the language of categories.

These descriptions have their usual meanings at every stage. A mono remains monic after pullback, and the test at the stage itself detects monicity. A power object in the slice satisfies this universal property after every base change. Conversely, a locally given classifying arrow is unique on overlaps and therefore descends. Membership of~$t$ in~$s$ says that~$(s,t)$ factors through~$R$, again a condition with a unique lift. To define the action on powers of a mono~$j:D\into D'$, classify the composite~$R\into P\times D\into P\times D'$. This specifies the direct image used in~$T[i]$.

Finite limits and finite coproducts admit the same interpretation by their stable universal properties~\cite[Theorems~7.9 and~7.11]{Sh}. The slices of~$\E$ are Heyting pretoposes, as required there. We may thus bind the auxiliary diagrams existentially within the scope of their parameters. Their unique comparison isomorphisms preserve all the formulas in which we use them. This expansion uses equality of parallel arrows only.

\paragraph{The translation.}
For~$K$ in the current slice and a tuple~$\bar v$ in the bounded types, write~$\varphi^\sharp(K,\bar v)$ for the translation. It evaluates atomic formulas in those types and commutes with truth, falsity and the propositional operations. Write~$i_*\bar v$ for the tuple transported by the corresponding~$T[i]$. The two remaining clauses are
\begin{align}
 (\exists z:T\,\psi)^\sharp(K,\bar v)
  &\ \equiv\quad
   \exists L\ \exists (i:K\into L)\ \exists z:T[L]\,
       \psi^\sharp(L,i_*\bar v,z)\,,\label{ex}\\
 (\forall z:T\,\psi)^\sharp(K,\bar v)
  &\ \equiv\quad
   \forall L\ \forall (i:K\into L)\ \forall z:T[L]\,
       \psi^\sharp(L,i_*\bar v,z)\,.\label{all}
\end{align}
On the right, $z:T[L]$ denotes a section in the current slice. The notation~$i:K\into L$ restricts an arrow quantifier by a conjunction with monicity in~\eqref{ex} and by an implication from monicity in~\eqref{all}. In~\eqref{all}, the auxiliary diagrams for~$T[L]$ and~$i_*\bar v$ are bound existentially in the consequent, before the universal quantifier over~$z$. We pull back the earlier data at each change of stage. An arrow~$i$ that was not monic may become monic after pullback, and we then use the diagrams at that stage. Their unique comparison isomorphisms identify the local interpretations on overlaps.

\begin{prop}[Comparison on every support]\label{compare}
For every support~$a$ over~$U$ and each tuple~$\bar v$ of bounded sections, with~$j^a$ acting componentwise, one has
\begin{equation}\label{comparison}
 \yo U\forces_{\Hh}\varphi(j^a\bar v)
 \quad\Longleftrightarrow\quad
 U\forces_{\st}\varphi^\sharp(K,\bar v)\,.
\end{equation}
The comparison holds after any pullback in~$\E$.
\end{prop}
\begin{proof}
Induct on the formula, simultaneously for all stages and supports. Lemma~\ref{bounded} handles the atomic formulas. Both semantics force truth everywhere and falsity precisely at the initial stage. Conjunction is evaluated componentwise. For implication, test every~$V\to U$ and apply the induction hypothesis to the pulled-back support and tuple. Representables suffice for these tests in~$\Hh$ because they generate and forcing is local.

For disjunction, group the members of a finite sheaf cover according to which disjunct they force. For each group take the union of its images in~$U$, using~$0$ for an empty group. By induction and descent of stack forcing~\cite[Lemma~7.3]{Sh}, each union forces the corresponding translation. The two unions cover~$U$, as required by the stack rule. Conversely, a binary union in the stack rule is itself a sheaf cover.

For the quantifier steps we use two ways of enlarging a support.
\begin{enumerate}
\item Given~$V\to U$ and an actual section~$z$ of~$T$ over~$V$, the restriction~$K_V$ of the old support and~$z$ fit into one chart over~$V$. Indeed, the label map~$\yo K_V\to M$ factors through a chart, and Lemma~\ref{bounded} bounds~$z$ by a chart. Taking the union of their finite index sets gives~$L=V\times B_F$ and a mono~$K_V\into L$ over~$V$. This mono is compatible with the actual labels. The section~$z$ is the image of a section of~$T[L]$.
\item Conversely, for every mono~$i:K_V\into L$ over~$V$, Lemma~\ref{extension} gives a support on~$L$ extending the old one. Every section of~$T[L]$ consequently yields an actual section of~$T$ over~$V$, and the transported old tuple still denotes the same sections.
\end{enumerate}

For an existential quantifier on the left, take local witnesses and apply the first fact on each member of the cover. Induction gives local witnesses to~\eqref{ex}. A finite jointly epimorphic cover may be replaced by the regular epi from its coproduct. The objects and arrows assemble over that coproduct by extensivity and the formula holds by locality~\cite[Lemma~7.3]{Sh}. Conversely, one may compose the regular epimorphisms for the successive stack witnesses in~\eqref{ex}, pulling back the earlier witnesses. Apply the second fact on this common cover, then induction, and conclude by sheaf locality.

For a universal quantifier on the left, take any test~$V\to U$, any extension in its slice, and any bounded witness, allowing further changes of stage for each quantifier. Apply the second fact at that stage and then induction to get~\eqref{all}. Conversely, to test an actual section over any~$V\to U$, use the first fact and instantiate~\eqref{all} at the resulting extension. Induction gives the required instance on the left. Each application of Lemma~\ref{extension} is confined to the stage of the instance being tested.
\end{proof}

The comparison holds in any elementary topos under our size convention. Autology enters when we turn the translated sentence into a subobject.

\begin{cor}[Representable traces]\label{trace}
If~$\E$ is autological, every definable subobject~$X\into T$ has representable pullback along every sheaf map~$h:\yo U\to T$.
\end{cor}
\begin{proof}
Choose a common chart for~$h$ and the finitely many constants in a formula defining~$X$, restricted to~$U$. Use its support to translate the formula by Proposition~\ref{compare}. Autology gives a subobject~$D\into U$ classifying this single stack sentence. By~\eqref{comparison} at every~$V\to U$ the subsheaves~$\yo D$ and~$h^*X$ of~$\yo U$ have exactly the same sections. Thus they coincide.
\end{proof}

\section{Definable classes and small maps}\label{classes}

Assume henceforth that~$\E$ is autological. An object of~$\C$ is a definable subobject~$X\into T$ with its ambient type specified. A morphism from~$X\into T$ to~$Y\into R$ is a sheaf map~$X\to Y$ whose graph is definable in~$T\times R$. An expression involving a definable map may always be expanded using its graph. Likewise quantifiers over a definable subobject abbreviate restricted quantifiers over its ambient type.

\begin{lem}[Logic of definable classes]\label{positive}
The category~$\C$ is positive Heyting. Its faithful functor to~$\Hh$ preserves finite limits, finite coproducts, images and dual images. It preserves and reflects monomorphisms. A morphism of~$\C$ is regular epic if and only if it is epic in~$\Hh$. Every sheaf map from a representable to an object of~$\C$ belongs to~$\C$.
\end{lem}
\begin{proof}
The identity graph is given by equality restricted to the object. Composition uses existential quantification over the middle variable. Lemma~\ref{naming} applies after composing a test map with the inclusion of its target into a type. Since representables generate~$\Hh$, a mono in~$\C$ must be monic in~$\Hh$. If a morphism of~$\C$ is invertible in~$\Hh$, transposing its graph defines the inverse in~$\C$.

Products, equalisers and finite sums are defined by the ordinary formulas in the indicated types. For example, the sum of two definable subobjects is the union of their images under the two injections. The induced arrows have definable graphs. Thus finite limits and disjoint pullback-stable coproducts are inherited. For~$f:X\to Y$ the sheaf image is defined by~$\exists x:X\,(f(x)=y)$. A sheaf epi in~$\C$ coequalises its kernel pair also in~$\C$. If~$g$ equalises it, the descended map has graph
\begin{equation*}
      \exists x:X\ (f(x)=y\ \wedge\ g(x)=z)\,.
\end{equation*}
This gives stable regular epi--mono factorisations, and conversely a regular epi must have invertible image mono. Every subobject in~$\C$ is therefore represented by a definable predicate, by taking its image. For~$D\into X$, the dual image along~$f$ is the predicate~$\forall x:X\,(f(x)=y\Rightarrow x\in D)$, where~$x\in D$ abbreviates the defining formula. This gives the required right adjoint.
\end{proof}

Use the membership relation for the label sheaf to define
\begin{equation*}
 S=\Ps M,\qquad
 E_*=\{(m,s)\in M\times S\mid m\in s\},\qquad
 \pi:E_*\to S,\quad (m,s)\mapsto s\,.
\end{equation*}
Membership makes~$\pi$ a morphism in~$\C$. We use this map to define smallness as in Section~\ref{intro}.

\begin{prop}[Identification of smallness]\label{small}
An arrow of~$\C$ is small if and only if its underlying sheaf map is representable on tests.
\end{prop}
\begin{proof}
The membership family is representable on tests by definition. The forward implication follows from pullback stability, Lemma~\ref{positive} and the descent assertion of Lemma~\ref{power}.

Conversely, suppose that~$f:X\to Y$ is representable on tests, with~$X\subseteq T$. We keep the choice of a code and the isomorphism it witnesses as part of the same covering object
\begin{equation*}
 W=\{(y,s,G)\in Y\times S\times\Ps(T\times M)
        \mid G\text{ is the graph of a bijection }X_y\longrightarrow s\}\,.
\end{equation*}
Here~$X_y(t)$ means~$t\in X$ and~$f(t)=y$. The graph condition says that each pair in~$G$ lies in~$X_y\times s$, that each element of~$X_y$ occurs with exactly one partner, and that each element of~$s$ occurs with exactly one partner. All three clauses are first-order formulas.

For any~$\yo U\to Y$ the pullback has domain~$\yo D$ for some~$D\to U$. Embed~$\yo D$ into~$M$ by a singleton coordinate. Together with the map to~$\yo U$ this gives a mono~$\yo D\into\yo U\times M$ and hence a code~$s$ on~$U$. Including its~$T$-coordinate as well gives a mono~$\yo D\into\yo U\times T\times M$. Its image is the graph~$G$ of the chosen bijection, so it defines a section of~$\Ps(T\times M)$ over~$U$. This lifts the given test to~$W$. Consequently~$W\to Y$ is a sheaf epi and hence a regular epi in~$\C$. Over~$W$ the graph~$G$ gives a definable isomorphism from the pullback of~$f$ to the pullback of~$\pi$ along~$(y,s,G)\mapsto s$. This is the required local classification.
\end{proof}

\begin{cor}[Separation and small objects]\label{sep}
Every monomorphism in~$\C$ is small. An object of~$\C$ is small exactly when it is isomorphic in~$\C$ to a representable. Thus Yoneda induces an equivalence~$\E\simeq\Sm(\C)$.
\end{cor}
\begin{proof}
A mono is isomorphic to the inclusion of its definable image. For every test into its codomain the pullback is representable by Corollary~\ref{trace}, so Proposition~\ref{small} applies. For an object over~$1=\yo 1$ use the identity test. A sheaf isomorphism from a representable to an object of~$\C$ and its inverse belong to~$\C$ by Lemma~\ref{positive}. Full faithfulness follows from Yoneda.
\end{proof}

\section{Dependent products and generation}\label{generation}

A section of a map over a small fibre has a small graph, even when its target is large. This observation allows us to construct dependent products in the restricted language.

\begin{prop}[Dependent products]\label{pi}
Every small map~$f:X\to Y$ in~$\C$ is exponentiable. If~$g:Z\to X$ is also small, then~$\Pi_f(g)$ is small over~$Y$.
\end{prop}
\begin{proof}
Fix an arbitrary~$g:Z\to X$ and presentations~$X\subseteq T$ and~$Z\subseteq R$. To represent sections over the fibres of~$f$, define the following object over~$Y$
\begin{equation*}
 H=\{(y,G)\in Y\times\Ps(T\times R)
        \mid G\text{ is the graph of a section of }g\text{ over }X_y\}\,.
\end{equation*}
Every pair~$(t,r)\in G$ must satisfy~$X_y(t)$, $r\in Z$ and~$g(r)=t$. For each~$t$ satisfying~$X_y(t)$ there must be a unique~$r$ with~$(t,r)\in G$. Membership in~$G$ then defines evaluation~$H\times_Y X\to Z$ over~$X$.

Given~$p:W\to Y$ in~$\C$ and~$h:W\times_Y X\to Z$ over~$X$, the transpose sends~$w$ to~$(p(w),G)$ with~$G$ determined by
\begin{equation*}
  (t,r)\in G\ \longleftrightarrow\
  \bigl(X_{p(w)}(t)\ \wedge\ r\in Z\ \wedge\ h(w,t)=r\bigr)\,.
\end{equation*}
The right side uses the graph of~$h$. This relation over~$W$ has domain isomorphic to~$W\times_Y X$, which is representable on tests over~$W$. Thus Lemma~\ref{power} produces the code, and the displayed equivalence defines the graph of the transpose. Extensionality makes it unique. Conversely evaluation recovers~$h$. The same graph argument with arbitrary sheaf~$W$ and sheaf~$h$, omitting definability, proves the ambient dependent product property as well.

If~$g$ is small, pull the whole diagram back along any~$\yo U\to Y$. It becomes the Yoneda image of~$D'\to D\to U$. For any test~$V\to U$, the sections of~$H$ over that test correspond exactly to maps~$V\times_U D\to D'$ over~$D$ by Yoneda. These bijections are natural in~$V\to U$. Thus the pullback of~$H$ to~$\yo U$ is represented by the dependent product of~$D'\to D$ along~$D\to U$ in~$\E$. Proposition~\ref{small} gives the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
We verify the small-map axioms and well-generation for the map~$\pi$ of Section~\ref{classes}. Small maps are stable under pullback by Proposition~\ref{small}. If~$g:Y\to Z$ is small, each test~$\yo U\to Z$ pulls~$Y$ back to a representable. When~$f:X\to Y$ is also small, testing~$f$ there proves that~$gf$ is small. Conversely, if~$gf$ is small, the comparison~$X\to Y\times_Z X$ is monic, and~$Y\times_Z X\to Y$ is a pullback of~$gf$. Composition and Corollary~\ref{sep} give smallness of~$f$.

In any slice over~$Y$, the terminal object is small. Products and equalisers of small families are small by pullback, composition and separation. Finite coproducts are small by testing on representables and using finite coproducts in~$\E/U$. Every subobject of a small family is small by separation and composition. This applies in particular to images and dual images inside small families, so the full subcategory inherits the required positive Heyting structure. Exponentiability was proved in Proposition~\ref{pi}.

Suppose that every map from a small object to~$Y$ factors through a mono~$X\into Y$. This applies to every sheaf test of~$Y$ by Lemma~\ref{positive}. The mono is therefore an isomorphism of sheaves and hence an isomorphism in~$\C$. This proves strong generation. If~$X\onto\yo U$ is regular epic, choose a finite jointly epic family~$U_j\to U$ on which there are lifts to~$X$. The lifts give an arrow~$\yo(\coprod_j U_j)\to X$ of~$\C$ whose composite with~$X\onto\yo U$ is a regular epimorphism. This proves relative projectivity. If a small object is a union of two subobjects, both subobjects are themselves small. Finally the initial object is strict, so any object mapping to it is initial. These checks give all four conditions of well-generation. Corollary~\ref{sep} supplies the asserted full subcategory and separation.
\end{proof}

\section{Powerclasses and finite supports}\label{powerclasses}

A \emph{powerclass}~$\mathcal P_s X$ represents the functor assigning to~$Y$ the subobjects of~$Y\times X$ that are small over~$Y$. For nondegenerate~$\E$, a finite support argument will show that the endofunctor~$X\mapsto\mathcal P_s X$ on~$\C$ has no initial algebra.

\begin{prop}[Powerclasses and quotients]\label{extra}
The category~$\C$ has powerclass objects for small subobjects. If~$e$ is a regular epi and~$fe$ is small, then~$f$ is small. Every equivalence relation with small first projection has an effective quotient.
\end{prop}
\begin{proof}
For~$X\subseteq T$ define
\begin{equation*}
 \mathcal P_s X=\{s\in\Ps T\mid
                     \forall t:T\ (t\in s\Rightarrow t\in X)\}\,.
\end{equation*}
The notation~$t\in X$ here denotes the defining predicate. A subobject~$D\into Y\times X$ in~$\C$ small over~$Y$ has a sheaf classifying map by Lemma~\ref{power}. The graph of this map is the definable predicate~$\forall t:T\,(t\in s\Leftrightarrow D(y,t))$, so the map belongs to~$\C$. Conversely, pulling back membership gives a small family. In particular, the underlying sheaf of~$\mathcal P_s X$ is canonically~$\Ps X$. For~$X=\yo A$, its sections over~$U$ correspond to subobjects of~$U\times A$ in~$\E$, so~$\mathcal P_s(\yo A)\cong\yo(\Pow_\E A)$. Since every mono is small by Corollary~\ref{sep}, $\mathcal P_s1$ already classifies all subobjects in~$\C$.

For the second assertion, pull~$e$ and~$f$ back to a representable test on the base of~$f$. The resulting regular epi has representable source. Its kernel pair is a subobject in~$\C$ of the square of this representable, so it too is representable by Corollary~\ref{sep} and closure under composition. Its effective quotient in~$\E$ is preserved by coherent Yoneda, so the target of the pulled-back epi is representable. This proves the assertion and allows~$\mathcal P_s$ to act on maps by direct image. Indeed, a direct image is a quotient of a small family, and its classifying map is definable by existential quantification. The identity and composition laws follow from the corresponding laws for images.

For an equivalence relation with small first projection, classify its fibres to obtain~$X\to\mathcal P_s X$. Equality of two equivalence classes is exactly the given relation. The regular image factorisation therefore provides an effective quotient.
\end{proof}

\paragraph{Restriction to a chart.}
For a type~$T$ write~$T_F\into T$ for the chart~$\yo(T_{\Top}[B_F])$ of Lemma~\ref{bounded}. For a definable~$X\into T$ write~$X_F$ for the object of~$\E$ representing~$X\cap T_F$, which exists by Corollary~\ref{trace}. Thus~$T_F$ is a sheaf and~$\yo X_F=X\cap T_F$ up to the canonical identification. We say that~$F$ supports a constant of type~$T$ if the corresponding section factors through~$T_F$.

\begin{lem}[Finite support]\label{fixed}
Let~$h:X\to Y$ be a definable morphism. If~$F$ supports all constants in a definition of its graph, then~$h$ restricts to a morphism~$X_F\to Y_F$ in~$\E$.
\end{lem}
\begin{proof}
For every type~$R$ one has~$R_G\cap R_{G'}=R_{G\cap G'}$. For the label type this follows by taking the common chart~$G\cup G'$ and inspecting the full default coordinates. Products and sums preserve this calculation. For powers, a representable subobject of~$\yo U\times R$ belongs to the chart of a power precisely if it factors through the corresponding subobject~$\yo U\times R_G$. Factoring through two such subobjects is the same as factoring through their intersection.

For each~$D$, permute the copies indexed by~$\mathbb N$. Such permutations act on~$M$ and hence, by induction, on every type. They act trivially on representable types and by direct image on restricted powers. They preserve all the operations and relations of the language without constants. A permutation fixing~$F$ pointwise acts identically on each~$T_F$. It therefore fixes every parameter occurring in the chosen formula for the graph of~$h$. Induction on this formula shows that it preserves the graph as a subobject of the ambient product.

Apply~$h$ to the test~$\yo X_F\to X$. Its value lies in a chart~$G\supseteq F$ of the target type. Choose a permutation~$\sigma$ interchanging each coordinate of~$G\setminus F$ with a distinct fresh copy of the same coordinate object, so that~$G\cap\sigma G=F$. The input is fixed. Since the graph is functional, the value is also fixed and lies in the chart~$\sigma G$. The intersection formula puts it in the chart~$F$. It thus factors through~$\yo Y_F$, giving the desired morphism by Yoneda.
\end{proof}

\begin{prop}[The obstruction in~$\C$]\label{no}
If~$\E$ is nondegenerate, no object~$X$ of~$\C$ admits a monomorphism~$\mathcal P_s X\into X$. In particular, this presentation has no initial algebra for its small powerclass endofunctor.
\end{prop}
\begin{proof}
Using the presentation of Proposition~\ref{extra}, we have~$(\mathcal P_s X)_F\cong\Pow_\E(X_F)$. Indeed, over a test~$\yo U$ the members on the left are the representable subobjects of~$\yo U\times T_F$ lying in~$\yo U\times X$, precisely the subobjects of~$U\times X_F$ in~$\E$. Choose~$F$ supporting the parameters of a putative mono~$\mathcal P_s X\into X$. By Lemma~\ref{fixed} it restricts to~$m:\Pow_\E(X_F)\to X_F$. The composite of~$\yo m$ with~$\yo X_F\into X$ is a restriction of the given mono, so~$m$ is monic. In the internal logic form the subobject
\begin{equation*}
 D=\{x\in X_F\mid \exists A\in\Pow_\E(X_F)\
                        (m(A)=x\ \wedge\ x\notin A)\}\,.
\end{equation*}
Monicity gives~$m(D)\in D\Longleftrightarrow m(D)\notin D$. This implies falsity intuitionistically, contradicting nondegeneracy.

By Lambek's lemma, an initial algebra~$\alpha:\Phi X\to X$ is invertible. Indeed, let~$u:X\to\Phi X$ be the unique algebra map into~$(\Phi X,\Phi\alpha)$. Since~$\alpha$ is an algebra map in the opposite direction, initiality gives~$\alpha u=1_X$. Thus~$u\alpha=\Phi(\alpha u)=1_{\Phi X}$. Taking~$\Phi=\mathcal P_s$ gives the second assertion.
\end{proof}

\section{Quotients of definable equivalence relations}\label{quotients}

For maps into a quotient, the symmetry argument of Lemma~\ref{fixed} fixes the output class but need not fix a representative. This distinction will allow us to identify different labellings of a graph. Since we have no smallness assumption on bisimilarity classes, we adjoin quotients of all definable equivalence relations.

\begin{thm}[Exact representation]\label{exact}
There is a fully faithful embedding~$\C\to\mathcal D$ into an exact category of classes that satisfies separation and is well-generated by its small objects. The same~$\pi$ represents smallness, and the embedding induces an equivalence on small objects. The category~$\mathcal D$ has a subobject classifier and powerclasses, and Propositions~\ref{pi} and~\ref{extra} hold in~$\mathcal D$.
\end{thm}

We use the usual presentation of the exact completion of a regular category by equivalence relations (see~\cite[Sections~5--6]{BM}). We describe the maps explicitly to track representability on tests and the representing map~$\pi$.

An object of~$\mathcal D$ is a presentation~$B=X/R$, where~$R$ is an equivalence relation on~$X$ in~$\C$. Write~$q_X:X\onto B$ for the quotient in~$\Hh$. A sheaf map~$X/R\to Y/S$ is a morphism in~$\mathcal D$ if the inverse image of its graph along~$q_X\times q_Y$ is definable in~$\C$. We regard~$\C$ as the full subcategory of equality presentations.

\begin{lem}[Logic of quotient presentations]\label{qlogic}
The resulting category~$\mathcal D$ is a Heyting pretopos. Its functor to~$\Hh$ preserves finite limits, finite coproducts, images, dual images and effective quotients. The inclusion~$\C\to\mathcal D$ using equality relations is full and preserves the positive Heyting structure. Every sheaf map from a representable into a quotient presentation belongs to~$\mathcal D$. Every subobject in~$\mathcal D$ of an object in~$\C$ is isomorphic over that object to one in~$\C$.
\end{lem}
\begin{proof}
By descent along epis, predicates on quotients correspond to predicates on representatives invariant under the presenting relations. We call such a predicate definable when its pullback is definable in~$\C$. Equality pulls back to the presenting relation. Substitution preserves the propositional operations, including implication. Both quantifiers over~$X/R$ reduce to quantifiers over~$X$ since~$q_X$ is epic. Thus definable predicates are closed under first-order logic, and definable graphs under composition.

A definable subobject of~$X/R$ is presented by its inverse image in~$X$ with the restricted relation. Products and sums use products and disjoint sums of the presentations and relations. Equalisers, images and dual images use the corresponding predicates as in Lemma~\ref{positive}. The kernel-pair argument there also applies to these graphs, so the regular epis are precisely the sheaf epis among the arrows. Transposing a definable graph gives a definable inverse whenever the sheaf map is invertible. For a monomorphism, the regular epi in this image factorisation is also monic, hence invertible. Thus every subobject has a definable predicate on representatives. On an equality presentation this is precisely a predicate of~$\C$. An equivalence relation on~$X/R$ pulls back to a definable equivalence relation~$R'$ on~$X$ containing~$R$. The projection to~$X/R'$ is its effective quotient. A map constant on its classes descends with the same graph on representatives. These arguments also give the stated preservation properties.

Finally, a sheaf map~$h:\yo U\to X/R$ lifts along~$q_X$ on a finite cover. Taking the coproduct gives~$\yo p:\yo V\onto\yo U$ and a lift~$k:\yo V\to X$ in~$\C$. The graph of~$h$ on representatives is given by~$\exists v:\yo V\,((\yo p)(v)=u\wedge R(k(v),x))$. Hence~$h$ belongs to~$\mathcal D$.
\end{proof}

\begin{lem}[Powerclasses of quotients]\label{qpower}
For each~$B=X/R$ the sheaf~$\Ps B$ has a presentation in~$\mathcal D$. It classifies the subobjects in~$\mathcal D$ whose projections to the parameter object are representable on tests.
\end{lem}
\begin{proof}
Every sheaf map~$\yo D\to B$ has representable image. This is the representable-image criterion for ideals of Awodey and Forssell~\cite[Theorem~3.7]{AF}. We verify it here directly. The kernel pair of~$\yo D\to B$ is a subobject of~$\yo D\times\yo D$ in~$\mathcal D$ by Lemma~\ref{qlogic}, hence comes from~$\C$ and is representable by Corollary~\ref{sep}. Its quotient in~$\E$ is preserved by~$\yo$ and thus represents the image. This observation applies also with target~$\yo U\times B$.

Taking images along~$1_{\yo U}\times q_X$ therefore induces a sheaf map~$\mathcal P_s X\cong\Ps X\to\Ps B$, since images commute with restriction. A section of~$\Ps B$ over~$U$ is a mono~$\yo D\into\yo U\times B$. Lift its~$B$-component to~$X$ after a representable cover~$\yo D'\onto\yo D$. The image of~$\yo D'$ in~$\yo U\times X$ is representable and maps onto the given subobject. Thus~$\Ps X\to\Ps B$ is surjective on tests. Pullback along~$1_{\yo U}\times q_X$ reflects equality of subobjects, since this map is epic. Pulling back the image of a family gives its~$R$-saturation. The kernel pair is therefore defined by
\begin{equation*}
 s\sim t\quad\Longleftrightarrow\quad
 \forall x:X\
 \bigl((\exists z\in s\,R(x,z))\ \Leftrightarrow\
       (\exists z\in t\,R(x,z))\bigr)\,.
\end{equation*}
The quotient presents~$\Ps B$, with~$q_X(x)\in[s]$ defined by~$\exists z\in s\,R(x,z)$. Finally, if~$D\into Y\times B$ belongs to~$\mathcal D$ and~$D\to Y$ is representable on tests, Lemma~\ref{power} gives its classifying arrow in~$\Hh$. Its graph is~$\forall b:B\,(b\in s\Leftrightarrow D(y,b))$, which is definable on representatives. Conversely every such arrow pulls back membership to a family of the indicated kind.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{exact}]
Pull back any mono in~$\mathcal D$ along a sheaf test of its codomain. By Lemma~\ref{qlogic} the test belongs to~$\mathcal D$ and the resulting subobject of the representable comes from~$\C$. Its domain is representable by Corollary~\ref{sep} and closure of small maps under composition.

For~$f:B\to Y$ representable on tests, repeat Proposition~\ref{small} using~$\Ps(B\times M)$ to code graphs of bijections~$B_y\to s$. Lemma~\ref{qpower} supplies definable membership, and every test of~$Y$ lifts to the object of such bijections by the same singleton labelling. The lifts are morphisms by Lemma~\ref{qlogic}. The converse follows by descent. Thus~$\pi$ still represents exactly the maps representable on tests, giving separation and~$\mathcal P_s B\cong\Ps B$. Testing at~$1$ recovers precisely the original small objects.

For~$Z\to B\to Y$ with~$B\to Y$ small, Lemma~\ref{qpower} supplies~$\Ps(B\times Z)$ and classifies the section graphs of Proposition~\ref{pi}. The proof of that proposition gives the adjunction and preservation of smallness. Lemma~\ref{qlogic} gives the logical structure and test maps used in the closure and generation arguments of Section~\ref{generation}. In particular, finite covers by representables still give the required small refinements.

If~$e$ is regular epic and~$fe$ is small, pull back over a test of the target of~$f$. The pulled-back domain of~$f$ is the image of a representable and thus representable by the first paragraph of the proof of Lemma~\ref{qpower}. This proves the quotient axiom and gives direct images for~$\mathcal P_s$. Effective quotients exist by exactness. Finally, $\mathcal P_s1$ classifies all subobjects since all monos are small. Its truth arrow classifies the full subobject of~$1$.
\end{proof}

\section{An indexed initial algebra}\label{algebra}

Following~\cite[Chapters~II--III]{JM}, we construct the algebra from small pointed well-founded graphs modulo bisimilarity. To prove initiality in every slice we decorate graphs using partial functions, as in the recursion argument of~\cite[Lemma~10.13]{Sh}.

\begin{thm}[Indexed initiality]\label{good}
In the exact category~$\mathcal D$ of Theorem~\ref{exact}, the endofunctor~$\mathcal P_s$ has an indexed initial algebra. If~$\E$ has a natural numbers object, $\mathcal D$ has a good material model in the sense of~\cite[Definition~10.11]{Sh}.
\end{thm}

We reason in the intuitionistic internal logic of~$\mathcal D$. For~$A\to I$, the powerclass in the slice is
\begin{equation*}
 \mathcal P_s^I A=\{(i,s)\in I\times\mathcal P_s A\mid
                       \forall a\in s\ (a\in A_i)\}\,.
\end{equation*}
Indeed, for~$Y\to I$ this formula classifies exactly the small families over~$Y$ whose members lie in~$Y\times_I A$. For~$k:J\to I$, the comparison~$k^*\mathcal P_s^I A\to\mathcal P_s^J(k^*A)$ sends~$(j,s)$ to~$(j,\{(j,a)\mid a\in s\})$. Its inverse projects the members to~$A$. This isomorphism identifies the two membership relations. Direct images commute with base change by stability of regular images. Thus an algebra~$\alpha:\mathcal P_s V\to V$ is \emph{indexed initial} if its pullback~$\alpha_I$ to every~$I$ is initial for~$\mathcal P_s^I$. By separation and composition, every subobject of a small family is small over the same base. Quantification over its powerclass therefore includes all its subobjects, even in the presence of additional parameters.

\paragraph{Graphs.}
Write~$P=(N,r)$ for a graph with~$N\in\mathcal P_s M$ and~$r\in\mathcal P_s(M\times M)$ satisfying~$r\subseteq N\times N$. Write~$z\prec_P u$ when~$(z,u)\in r$, suppressing~$P$ when convenient. A subobject~$A\subseteq N$ is \emph{progressive} if
\begin{equation*}
  \forall u\in N\ \bigl((\forall z\prec u\ \ z\in A)\Rightarrow u\in A\bigr)\,.
\end{equation*}
The graph is \emph{well-founded} if every progressive~$A$ equals~$N$. This is a formula, since~$A$ ranges over the elements of~$\mathcal P_s M$ contained in~$N$. Let~$G$ consist of the pairs~$(P,x)$ with~$P$ well-founded and~$x\in N$. We require neither extensionality nor reachability from~$x$. In particular, any node of the same graph may serve as the distinguished point.

A \emph{bisimulation} between~$P$ and~$Q$ is a relation~$B$ between their node objects such that whenever~$u\mathrel{B}v$, each predecessor of~$u$ has a~$B$-related predecessor of~$v$ and conversely. Every such relation is a subobject of a small product and can be quantified over in~$\mathcal P_s(M\times M)$. Declare~$(P,x)\sim(Q,y)$ if some bisimulation relates~$x$ to~$y$. Diagonals, converses and relational composites of bisimulations give reflexivity, symmetry and transitivity, respectively. Form the effective quotient~$G\onto V$ in~$\mathcal D$ and denote the image of~$(P,x)$ by~$[P,x]$.

\begin{lem}[Predecessor classes]\label{unfold}
There is an isomorphism
\begin{equation*}
 \delta:V\longrightarrow\mathcal P_s V,\qquad
 \delta[P,x]=\{[P,z]\mid z\prec x\}\,.
\end{equation*}
\end{lem}
\begin{proof}
The predecessors of~$x$ form a subobject of the small node family. Their image in~$V$ is small by the quotient axiom. A bisimulation matches predecessors in both directions, so their images agree for equivalent pointings. This gives~$\delta$ by descent.

For fixed graphs~$P,Q$, define~$u\mathrel{B}v$ by~$[P,u]=[Q,v]$. Effectiveness says that any such pair is related by some bisimulation. Every pair in that bisimulation belongs to~$B$, so the witnesses for the two predecessor conditions also witness them for~$B$. Thus~$B$ is a bisimulation. If~$\delta[P,x]=\delta[Q,y]$, every predecessor of~$x$ is matched by~$B$ with a predecessor of~$y$ and conversely. Hence~$B\cup\{(x,y)\}$ is still a bisimulation. Both relations are small by separation. It follows that~$[P,x]=[Q,y]$, proving monicity.

It remains to factor each test~$\yo U\to\mathcal P_s V$ through~$\delta$. The test specifies a mono~$\yo D\into\yo U\times V$. Pull back~$G\onto V$ to~$\yo D$. Relative projectivity gives a regular epi~$\yo D'\onto\yo D$ and a lift~$\yo D'\to G$ of the composite to~$V$. Write~$p:\yo D'\to\yo U$ for the structure map and~$N\to\yo D'$ for the node family of these pointed graphs.

In~$\mathcal D/\yo U$ take the node object
\begin{equation*}
  1_{\yo U}+\Sigma_p N\,,
\end{equation*}
where~$\Sigma_p$ means composition with~$p$. The first summand supplies a new root in each fibre over~$\yo U$. In the second summand keep the original edges within each fibre of~$N\to\yo D'$, and make precisely the distinguished nodes of those fibres predecessors of the root. Since~$p$ is a map between representables, it is small. By composition and finite sums the node object is small over~$\yo U$. Since~$\yo U$ is small, its total object is representable and admits a mono into~$M$. This supplies labels, and the edge relation is small by separation in the relative square.

Any progressive subobject restricts to a progressive subobject in each of the original graphs, because their predecessor relations are unchanged. Induction in these graphs includes every node of the second summand, and progressiveness then includes the root. This argument allows arbitrary parameters, so the new labelled graph defines a section of~$G$ over~$\yo U$. The graph of each fibre inclusion is a bisimulation between the original graph and the new graph, since the included nodes have exactly their original predecessors. The predecessor classes of the root therefore give exactly the prescribed family, since~$\yo D'\onto\yo D$ is epic. Every test factors through the mono~$\delta$, which is consequently invertible by strong generation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{good}]
Put~$\alpha=\delta^{-1}$. Fix a base~$I$ and an algebra~$a:\mathcal P_s^I A\to A$ in~$\mathcal D/I$. We work over~$I$ with a well-founded graph~$P=(N,r)$ as an additional parameter. We first construct a unique decoration of its nodes by elements of~$A$ satisfying
\begin{equation}\label{decorate}
     h_P(u)=a\bigl(\{h_P(z)\mid z\prec u\}\bigr)\,.
\end{equation}
Consider partial functions~$k:N\rightharpoonup A$ with predecessor-closed domain that satisfy~\eqref{decorate} wherever defined. We can quantify over their graphs in the powerclass of~$N\times A$ relative to the parameters. Indeed, a graph projects isomorphically onto a subobject of the small node family. The image of a predecessor family under~$k$ is also small whenever the function is defined there, by the quotient axiom.

Two such functions agree on their common domain. To see this, induct on~$u$ with the assertion that if both functions are defined at~$u$, their values agree. Under this hypothesis they are both defined at every predecessor. Induction makes the two images of the predecessor family equal, and~\eqref{decorate} gives equality at~$u$.

Let~$H(u,b)$ mean that some such partial function takes the value~$b$ at~$u$. Agreement makes~$H$ functional. Its projection to~$N$ is monic, so~$H$ is small over the parameters by separation and composition. This is why taking the union of the graphs works even though the family of partial functions may be large. A witness at~$u$ already supplies values at all its predecessors. By agreement these are their only values in~$H$. Hence~$H$ has predecessor-closed domain and satisfies~\eqref{decorate} there.

Suppose all predecessors of~$u$ lie in the domain of~$H$. Adjoin to~$H$ the pair~$(u,b)$, where~$b$ is obtained by applying~$a$ to the image of these predecessors. If~$u$ already has a value, the equation forces it to equal~$b$. If~$u$ is a predecessor of an old node in the domain, predecessor closure already puts~$u$ in that domain. Thus the enlarged relation is functional, preserves the equations at old nodes and satisfies the equation at~$u$. It is an admissible partial function witnessing~$H(u,b)$, without any case split on membership of~$u$ in the domain. The domain is progressive, hence all of~$N$. The projection~$H\to N$ is now both monic and regular epic, hence invertible. Thus~$H$ is the graph of the unique morphism~$h_P$ in the slice.

The construction is uniform in the graph and independent of its distinguished point. For a bisimulation~$B$ between~$P$ and~$Q$, induction on~$u$ proves that for every~$v$ with~$u\mathrel{B}v$ one has~$h_P(u)=h_Q(v)$. Indeed, the two sets of predecessor values agree by the two clauses of bisimulation and the induction hypothesis. Consequently the value at the distinguished node descends to~$h:I\times V\to A$ over~$I$. On representatives~\eqref{decorate} gives
\begin{equation*}
        h=a\circ\mathcal P_s^I(h)\circ\delta_I\,,
\end{equation*}
where~$\delta_I$ is the pullback of~$\delta$. Equivalently, $h\circ\alpha_I=a\circ\mathcal P_s^I(h)$. Conversely, for any algebra morphism~$k$, the assignment~$u\mapsto k(i,[P,u])$ decorates~$P$ over~$i$. Uniqueness of the decoration gives~$k=h$ on representatives, hence on~$I\times V$. This proves indexed initiality.

Finally, suppose~$\E$ has a natural numbers object~$N_0$. The zero and successor maps on~$\yo N_0$ are disjoint monomorphisms and jointly epic. Let~$L\into I\times\yo N_0$ contain zero and be closed under successor over~$I$. Pulling back along any test~$\yo U\to I$ gives a representable subobject of~$\yo(U\times N_0)$ by separation and composition. In~$\E/U$, induction for~$U\times N_0$ makes this subobject the whole object, since natural numbers objects in an elementary topos are stable under base change. Every test of~$I\times\yo N_0$ therefore factors through~$L$. Strong generation gives~$L=I\times\yo N_0$.

For a section~$b:I\to A$ and an endomorphism~$s:A\to A$ over~$I$, use predecessor-closed partial functions on~$\yo N_0$ with equations~$k(0)=b$ and~$k(n+1)=s(k(n))$ wherever defined. The preceding induction shows that any two agree on their common domain. The union~$k$ of all such partial functions has small graph by the previous argument. Its domain contains zero by adjoining~$(0,b)$ and is closed under successor by adjoining~$(n+1,s(k(n)))$ whenever~$k(n)$ exists. Disjointness and monicity of the constructors ensure the new values respect both equations. Induction gives the unique total recursive map. Thus~$\yo N_0$ is a small natural numbers object for arbitrary targets in~$\mathcal D$. Together with Theorem~\ref{exact} and indexed initiality, this verifies all five conditions of~\cite[Definition~10.11]{Sh}.
\end{proof}

When~$\E$ is nondegenerate, it follows that~$\C$ is not exact. Otherwise every equivalence relation used in Section~\ref{quotients} would have an effective quotient in~$\C$. The inclusion into~$\mathcal D$ would preserve it because it preserves kernel pairs and regular epis. The inclusion would then be an equivalence preserving~$\pi$, hence also small maps and powerclasses. Lemma~\ref{unfold} would contradict Proposition~\ref{no}.

\section{External size and scope}\label{size}

For externally small~$\E$, the charts, types, constants and formulas form sets. Thus~$\C$ and~$\mathcal D$ admit externally small presentations, yet their hom-sets may exceed a prescribed bound.

Suppose~$1$ is projective in~$\E$. In any presentation as in Theorem~\ref{main} with representing map~$\pi:E_*\to S$, every small object is isomorphic to the fibre over a global element of~$S$. Indeed, the cover of~$1$ in the local classification admits a refinement by a regular epimorphism~$V\onto 1$ with~$V$ small. This is an epimorphism in the full subcategory of small objects, so it splits by projectivity. Pulling the classification back along a splitting gives a global code. Thus the cardinality of the external hom-set~$\operatorname{Hom}(1,S)$ bounds the number of isomorphism classes of small objects.

For example, let~$\kappa$ be strongly inaccessible and take~$\E=\Set_{V_\kappa}$, the category of sets and functions in~$V_\kappa$, viewed from the ambient universe. Since~$V_\kappa$ satisfies ZFC, this topos is autological by~\cite[Theorem~7.22 and the following observation]{Sh}. Its terminal object is projective. There are exactly~$\kappa$ isomorphism classes of objects, since the cardinals below~$\kappa$ are unbounded in~$\kappa$ and~$\kappa$ is regular. Hence no such presentation can have all hom-sets of cardinality less than~$\kappa$.

This example also explains the restriction on sheaf predicates. The maps~$U\to\mathbb N$ with finite image form a subsheaf of~$\yo\mathbb N$ on~$\Set_{V_\kappa}$, since finiteness of the image is local for finite jointly epic families. This subsheaf contains every point but omits the identity. It cannot be representable, since a subset containing every point is all of~$\mathbb N$.

Both presentations recover~$\E$ and its power objects without requiring a universal object or a functorial choice of codes. The indexed initial algebra in~$\mathcal D$ supplies material sets. We do not claim that every small object is isomorphic to the object of members of a pure material set.

\end{document}